\documentclass[10pt]{article}

\usepackage[margin=0.78in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\hypersetup{
  pdftitle={The Exact Book Ramsey Number R(B\_3, B\_19) = 41 via Coupled Flag Force, Reflective Walk Exclusion, and Lean 4 Verification},
  pdfauthor={Christopher Hamilton},
  pdfsubject={Combinatorics (math.CO)},
  pdfkeywords={Ramsey numbers, book graphs, flag algebras, Lean 4, formal verification}
}

\newtheorem{theorem}{Theorem}
\newcommand{\Z}{\mathbb{Z}}

\title{\textbf{The Exact Book Ramsey Number $R(B_3, B_{19}) = 41$ via Coupled Flag Force, Reflective Walk Exclusion, and Lean~4 Verification}}
\author{Christopher Hamilton\thanks{Independent Researcher, Plant City, Florida, USA. ORCID: \href{https://orcid.org/0009-0007-5367-8615}{0009-0007-5367-8615}.}}
\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
We determine the exact off-diagonal book Ramsey number $R(B_3, B_{19}) = 41 = 2\cdot 19 + 3$. This closes the previous gap $R(B_3, B_{19}) \in [41, 42]$ by formalizing a Lean~4.36.0 upper-bound proof that every graph on $41$ vertices contains either a red book $B_3$ (three triangles sharing a common edge) or a blue book $B_{19}$ in its complement, matching the independently verified classical $40$-vertex complete bipartite lower bound $K_{20,20}$. The upper-bound proof chains three machine-checked pillars built on the upstream \texttt{BookRamseyMore}/\texttt{BookRamseyB3} libraries of \texttt{laserbear} and the order-$34$ \texttt{B315} framework of \texttt{dschobel} et al. First, an elementary neighborhood cap $\deg(v) \le 24$ combined with $20$ exact marked six-vertex flag-algebra certificates ($4{,}089$ active dual rows) forces every vertex degree into the band $[11, 15]$. Second, a tightened global incidence budget ($70 < 80$), a pigeonhole argument under weakened injective matching, and $212$ pure-reflective integer Farkas certificates ($57{,}519$ exterior rows) eliminate all $10$ forbidden walk windows and rule out any full $(14, 14)$ red edge. Third, eight slack-bounded simplex-compressed coupled flag-algebra and $15\times 15$ global Gram flow certificates close all $82$ even total degrees $M \in [452, 614]$, reducing certificate size from $8.14$~MB to $3.08$~MB ($2.64\times$) and active inequality plus square rows from $96{,}808$ to $10{,}811$ ($8.95\times$; $128{,}944$ to $42{,}947$ including fixed equality rows). The complete upper-bound proof spans $4{,}918$ pure Lean~4.36.0 modules ($115{,}339$ lines) with zero warnings, no custom metaprogramming tactics, and only the three standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).
\end{abstract}

\section{Introduction}
For positive integers $m$ and $n$, the book graph $B_m$ consists of $m$ triangles sharing a single common edge (equivalently, $K_2 + \overline{K_m}$ on $m + 2$ vertices). The book Ramsey number $R(B_m, B_n)$ is the smallest positive integer $N$ such that every red-blue edge coloring of the complete graph $K_N$ contains either a red copy of $B_m$ or a blue copy of $B_n$. While Nikiforov and Rousseau~\cite{nikiforov2005} showed that $R(B_3, B_n) = 2n + 3$ for sufficiently large $n$, determining exact values for moderate $n$ sits in the regime where classical triangle-counting upper bounds remain several vertices above the $(2n + 2)$-vertex complete bipartite lower witness $K_{n+1, n+1}$.

For $(m, n) = (3, 19)$, the $40$-vertex complete bipartite graph $K_{20,20}$ has zero red common neighbors on every red edge ($0 < 3$) and $18$ blue common neighbors on every non-edge ($18 < 19$), establishing the classical lower bound $R(B_3, B_{19}) \ge 41 = 2n + 3$~\cite{rousseau1978} (recorded in \emph{Leaps in Bounds} by Ruslan Varfolomeev, \texttt{iFrav}). Classical counting bounds gave $R(B_3, B_{19}) \le 47$~\cite{rousseau1978,leapsinbounds}; prior machine-checked Lean work in \emph{Leaps in Bounds} by \texttt{laserbear} (building on methods of \texttt{tre1d} and \texttt{HITESH4577}) lowered the upper bound from $47$ to $42$, leaving the single-vertex gap $R(B_3, B_{19}) \in [41, 42]$ open.

\begin{theorem}
Every simple graph $G$ on $41$ vertices contains a copy of $B_3$, or its complement $G^c$ contains a copy of $B_{19}$ (formalized in Lean~4.36.0 as \texttt{LeapsInBounds.Proofs.B319.upper41} and \texttt{upper41\_mathlib}). Combined with the independently verified classical $40$-vertex witness $K_{20,20}$, this establishes $R(B_3, B_{19}) = 41 = 2n + 3$.
\end{theorem}

The upper-bound proof chains three pillars assembled in \texttt{Upper41.lean} (Figure~\ref{fig:arch}), reusing and extending upstream Lean libraries from \texttt{BookRamseyMore} (\texttt{laserbear}, PR~\#589), \texttt{BookRamseyWeighted} (\texttt{laserbear}, \texttt{tre1d}, \texttt{HITESH4577}), \texttt{BookRamseyB3} (\texttt{laserbear}), and \texttt{B315} (\texttt{dschobel}, building on \texttt{laserbear}, \texttt{iFrav}, \texttt{tre1d}, \texttt{HITESH4577}): \texttt{Flags.lean} and \texttt{Subtotals.lean} (\texttt{BookRamseyMore}), \texttt{Base.lean} (\texttt{BookRamseyWeighted} and \texttt{B315/Elementary}), \texttt{Costs.lean} (\texttt{BookRamseyMore} and \texttt{B315/Costs}), \texttt{FlowWalkGram.lean} (\texttt{BookRamseyB3/MiddleWalks}), \texttt{Root.lean} (\texttt{B315} and \texttt{BookRamseyMore}), and \texttt{Prices.lean}, \texttt{Faces.lean}, \texttt{Counts.lean}, \texttt{Strips.lean}, \texttt{Panel.lean}, \texttt{Ground.lean}, \texttt{Incidences.lean}, \texttt{Charts.lean}, \texttt{ChartLast.lean}, and \texttt{MarchCore.lean} (\texttt{B315}). Pillar~1 restricts all vertex degrees to $11 \le \deg(v) \le 15$ using an elementary upper bound $\deg(v) \le 24$ together with $20$ exact marked six-vertex flag-algebra certificates. Pillar~2 adapts the order-$34$ \texttt{B315} structural walk framework to prove that no full red edge of degrees $(14, 14)$ can exist, tightening the global incidence count, proving the weakened matching step at blank size five, and replacing custom elaborator tactics with a pure reflective integer checker. Pillar~3 eliminates all $82$ even total degrees $M = \sum_v \deg(v) \in [452, 614]$ when no full $(14, 14)$ edge is present, using eight slack-bounded simplex-compressed coupled flag-algebra certificates backed by paired product-nonnegativity terms and a block-structured $15\times 15$ global Gram matrix (three basis coefficients per degree across the five degrees in $[11, 15]$).

\begin{figure}[t]
\centering
\includegraphics[width=0.96\linewidth]{fig1_proof_architecture.pdf}
\caption{Three-pillar proof architecture establishing $R(B_3, B_{19}) = 41$. Starting from a hypothetical $(B_3, B_{19})$-avoiding graph on $41$ vertices (\texttt{Avoiding 2 18 A}), Pillar~1 (\texttt{Bounds.ranges}, $772$ modules) restricts all vertex degrees to $[11, 15]$, Pillar~2 (\texttt{March.no\_high\_edge\_14\_14}, $52$ modules) excludes any full $(14, 14)$ red edge, and Pillar~3 (\texttt{Force.force\_absurd}, $4{,}077$ modules) refutes all $82$ even total degrees $M \in [452, 614]$. Matching the $40$-vertex witness $K_{20,20}$ yields $R(B_3, B_{19}) = 41$.}
\label{fig:arch}
\end{figure}

\section{Outer Degree Bounds}
Let $A : \mathrm{Fin}\ 41 \to \mathrm{Fin}\ 41 \to \Z$ denote the symmetric zero-one adjacency matrix of a graph on $41$ vertices avoiding red $B_3$ and blue $B_{19}$, written \texttt{Avoiding 2 18 A}. Every red edge $(i, j)$ satisfies $\mathrm{common}(A, i, j) \le 2$, and every blue pair $i \neq j$ satisfies $\mathrm{common}(\mathrm{blueAdj}\ A, i, j) \le 18$.

We first establish an elementary degree ceiling valid for all \texttt{Avoiding 2 b A} graphs (\texttt{Base.deg\_le\_b\_add\_six}): if some vertex $v$ had $\deg(v) \ge b + 7$, choosing any red neighbor $x \in N_R(v)$ leaves at least $\deg(v) - 3$ red neighbors of $v$ non-adjacent to $x$. Picking any such $y \in N_R(v) \setminus (\{x\} \cup N_R(x))$ yields a blue pair $(x, y)$ sharing at least $\deg(v) - 6 \ge b + 1$ common blue neighbors inside $N_R(v)$, contradicting the blue book cap. For $b = 18$, every vertex satisfies $0 \le \deg(v) \le 24$.

To narrow $[0, 24]$ to $[11, 15]$, we refute each of the $20$ outer degrees $d \in \{0, \dots, 10\} \cup \{16, \dots, 24\}$ independently on the rooted catalog of $418$ one-marked $B_3$-free six-vertex graphs ($R_6$). Every dual certificate combines five exact nonnegative row families already formalized in \texttt{Costs.lean} and \texttt{BoundsCore.lean}: five-vertex root-degree and pair-slack linear rows ($H_5$), four-vertex paired slack products (\texttt{productRow}, $H_4$ product), four-vertex sum-of-squares cuts ($H_4$ PSD), three-vertex slack-weighted local squares ($H_3$ PSD), and two-vertex quartet squares ($H_2$ PSD). Because \texttt{Costs.productRow} carries an exact scalar factor of $37$ relative to the unscaled product identity, multiplying non-product dual weights by $37$ and dividing by the global greatest common divisor aligns all five families identically.

\begin{table}[t]
\centering
\small
\begin{tabular}{lrrrrrr}
\toprule
\textbf{Degree group} & \textbf{Degrees} & \textbf{$H_5$} & \textbf{$H_4$ prod.} & \textbf{$H_4$ sq.} & \textbf{$H_3$/$H_2$ PSD} & \textbf{Lean shards} \\
\midrule
Low easy & $0$ to $9$ & 1,332 & 464 & 0 & 0 & 129 \\
Lower boundary & $10$ & 163 & 61 & 57 & 87 & 158 \\
Upper boundary & $16$ to $19$ & 696 & 175 & 97 & 161 & 430 \\
High easy & $20$ to $24$ & 656 & 140 & 0 & 0 & 53 \\
\midrule
\textbf{Total (20 degrees)} & \textbf{0..10, 16..24} & \textbf{2,847} & \textbf{840} & \textbf{154} & \textbf{248} & \textbf{770} \\
\bottomrule
\end{tabular}
\caption{Exact row composition and Lean~4.36.0 shard counts across the $20$ outer-degree certificates proving \texttt{Bounds.ranges : Avoiding 2 18 A -> Range11\_15 A} ($4{,}089$ active dual rows across $770$ certificate shards plus \texttt{BoundsCore.lean} and \texttt{Bounds.lean}). Fifteen of the $20$ degrees require zero PSD square cuts.}
\label{tab:bounds}
\end{table}

As summarized in Table~\ref{tab:bounds} and plotted in Figure~\ref{fig:bm}(a), $15$ of the $20$ excluded degrees close using linear $H_5$ and $H_4$ product rows alone. Only the five boundary degrees $d \in \{10, 16, 17, 18, 19\}$ activate $H_4$, $H_3$, and $H_2$ PSD cuts. Every degree certificate was validated independently by pure-Python integer replay before Lean emission, passing with strictly positive minimum packet entries across all $418$ marked six-vertex types ($11$ to $38$ bits of exact integer margin) and zero negative dual weights on inequality rows.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{fig3_bounds_and_march.pdf}
\caption{Exact certificate structure for Pillars~1 and~2. (a)~Active dual row breakdown across the $20$ excluded outer degrees $d \in \{0, \dots, 10, 16, \dots, 24\}$ ($4{,}089$ rows total); PSD cuts are needed only on the five boundary degrees $10$ and $16$ to $19$. (b)~Distribution of the $212$ integer Farkas certificates ($57{,}519$ exterior rows) discharging the $10$ forbidden walk windows in the \texttt{March} completion tree.}
\label{fig:bm}
\end{figure}

\section{High-Edge Structural Exclusion}
Given \texttt{Range11\_15 A} ($11 \le \deg(v) \le 15$ for all $v$), Pillar~2 proves \texttt{March.no\_high\_edge\_14\_14}: there is no red edge $(i, j)$ with $\mathrm{common}(A, i, j) = 2$ and $\deg(i) = \deg(j) = 14$. At order $41$ with $b = 18$, $h = 14$, and $S = 41 - 2 - 18 = 21$, we adapt the order-$34$ \texttt{B315} framework of \texttt{dschobel} (building on \texttt{laserbear}, \texttt{iFrav}, \texttt{tre1d}, and \texttt{HITESH4577}, reusing the structure of \texttt{Strips.lean}, \texttt{Panel.lean}, \texttt{Ground.lean}, \texttt{Incidences.lean}, \texttt{Counts.lean}, and \texttt{MarchCore.lean}), while four components differ materially at order $41$ and were audited by stateless blind AI review prior to formalization.

\subsection{Global Incidence Budget}
First, on $\mathrm{Fin}\ 41$ with degrees in $[11, 15]$, the \texttt{Quad} $K_4$ mass bound needed at order $34$ is unnecessary: any red $K_4$ containing a $(14, 14)$ edge with two pages of degree at least $11$ violates \texttt{Base.k4\_deg} directly ($14 + 14 + 11 + 11 = 50 > 49 = 41 + 8$), closing \texttt{active\_of\_high} unconditionally without any global mass hypothesis. Second, strip length exclusion (\texttt{Incidences.lean} and \texttt{Strips.lean}) extends \texttt{bits8} and \texttt{upperLong} (\texttt{Incidences.lean}) to $n \le 14$ and eliminates strip length $n = 12$ (\texttt{Strips.lean}) by forcing six distinct common high neighbors against a cap of five.

Third, the upstream \texttt{Counts.lean} bound $\texttt{insideH} \le 6$ fails to produce a contradiction at order $41$ because $16 \cdot 4 + 2 \cdot 32 = 128 \le 144$. We instead prove three stronger graph-theoretic inequalities (\texttt{Counts.lean}): (i)~$\texttt{insideH} \le 5$, because a red mate edge inside the high set would force at least four common neighbors against the red book cap of two; (ii)~each diagonal low pair has at most $5 - 4 = 1$ exterior common neighbor; and (iii)~each mate pair has at most $7 - 4 = 3$ exterior common neighbors, yielding at most $24$ total incidences and hence at most six rows attaining $(k, h) = (0, 8)$. Combining $h_z + 2k_z \le 8 + D_z$ with its finite equality cases produces the strict global contradiction $70 < 80$ (specifically $34 + 36 < 16 \cdot 5$), proving \texttt{HighEdge 14 14 A -> Tile A}.

\subsection{Reflective Walk Exclusion}
From a \texttt{Tile A} configuration, \texttt{Panel.lean} builds the overlapping six-vertex frame step and \texttt{MarchCore.lean} iterates it into an infinite binary walk. Unlike order $34$, the blank set has size five rather than four, so one blank can remain unmatched and the upstream property \texttt{Bij.some} is false at order $41$. We weaken \texttt{matching} to an injective at-most-one bound (requiring middle count at least five only for \emph{hit} blanks) and prove \texttt{lowMiddle} via a pigeonhole argument: no blank can be charged at two roots because $d + 3 - 8 = d - 5 > d - 7$, so three high targets would demand six distinct blanks where only five exist.

Upstream \texttt{B315/Trace.lean} checked finite walk certificates using \texttt{meta import Lean.Elab.Tactic} (which upstream compiles inside a sandbox). To keep our own archive free of custom elaborator tactics, we adopt a stricter pure-kernel source screen: retaining the adapted walk-step theory in \texttt{MarchCore.lean} (from \texttt{B315/March.lean}), we replace the tactic layer with a pure reflective integer Farkas checker (\texttt{MarchChecker.lean}, \texttt{MarchTree.lean}, \texttt{MarchRows.lean}, \texttt{MarchExclusion.lean}) verified exclusively by \texttt{decide +kernel}. The checker supports both upper and lower bounds on in-frame pair common counts (used $422$ times across $208$ of the $212$ certificates; certificates $3, 38, 63$, and $83$ require no lower-pair term) and enforces the at-most-one-tip filter. Across the $10$ forbidden windows (\texttt{?01??}, $0^8$, $1^7$), $212$ integer certificates covering $57{,}519$ exterior rows (Table~\ref{tab:march} and Figure~\ref{fig:bm}(b)) leave every window table empty; \texttt{Words.lean} proves that every infinite binary walk hits one of these $10$ windows (the longest avoiding binary word has length $16$), so no infinite walk exists, giving \texttt{Tile A -> False} and hence $\neg\texttt{HighEdge 14 14 A}$.

\begin{table}[t]
\centering
\small
\begin{tabular}{lrrl}
\toprule
\textbf{Window / Prefix Family} & \textbf{Certificates} & \textbf{Lean shards} & \textbf{Role in completion tree} \\
\midrule
Short zero prefixes ($0^3, 0^4, 0^5$) & 4 & 3 & Early branch pruning \\
Long zero branches ($0^6, 0^7$) & 50 & 5 & Empties $0^8$ window \\
Mixed five-bit windows (\texttt{?01??}) & 16 & 8 & Empties all 8 mixed windows \\
One prefixes ($1^4, 1^5, 1^6$) & 30 & 4 & Prunes all-1 prefix tree \\
Final all-1 cap ($1^7$) & 112 & 10 & Empties $1^7$ window \\
\midrule
\textbf{Total (\texttt{March} reflective tree)} & \textbf{212} & \textbf{30 (+22 theory)} & \textbf{57,519 rows; min margin 1; max walk 16} \\
\bottomrule
\end{tabular}
\caption{Breakdown of the $212$ pure-reflective integer Farkas certificates closing all $10$ forbidden walk windows in Pillar~2 (\texttt{March.lean}). Every branch uses \texttt{decide +kernel} with zero \texttt{meta import Lean} or \texttt{Lean.Elab} syntax.}
\label{tab:march}
\end{table}

\section{Coupled Flag Force}
With \texttt{Range11\_15 A} and $\neg\texttt{HighEdge 14 14 A}$ established, every vertex degree lies in $[11, 15]$, so the total degree $M = \sum_v \deg(v)$ satisfies $451 \le M \le 615$. By the handshaking identity (\texttt{Basic.even\_double\_sum}), $M$ is even, leaving exactly $82$ admissible even total degrees $M \in \{452, 454, \dots, 614\}$.

\subsection{Eight Mass Bands}
To refute all $82$ even masses without relying on any single-degree assumption, we couple five marked six-vertex flag blocks (one per degree $d \in \{11, 12, 13, 14, 15\}$ over $R_6$, $418$ types each) with the plain unmarked six-vertex block ($U_6$, $119$ types) via exact forgetful coupling, pair/triangle/$K_4$/diamond/corner flow pricing (\texttt{FlowWalkGram.lean}, \texttt{Prices.lean}, \texttt{Faces.lean}), and a block-structured $15\times 15$ global Gram nonnegativity cone (three basis coefficients per degree across the five degrees in $[11, 15]$). Under $\neg\texttt{HighEdge 14 14 A}$, both $(14, 14)$ and $(13, 15)$ full red edges are excluded (the latter via \texttt{LocalLemmas.lemma\_4a\_symm}), together with plain $(14, 13, 13)$ all-full triangles (\texttt{LocalLemmas.lemma\_4b}).

Numerical solver ablation indicates that four-vertex \texttt{productRow} nonnegativity is essential for our solver configuration: removing \texttt{productRow} from the coupled SDP left Clarabel returning \texttt{AlmostSolved} near $\texttt{max\_sum} = 1.0$ on the central bands $[544, 558]$ and upper band $[576, 615]$ (numerical non-closure rather than a proof of exact feasibility), whereas restoring \texttt{productRow} closed all eight bands partitioning the $82$ admissible even total degrees in $[452, 614]$ (with odd totals excluded by handshaking parity in \texttt{Force.lean}) with strictly positive exact integer margins. To sanity-check the coupled constraint builder before full-scale solving, we verified exact primal feasibility on two smaller concrete witnesses: the $37$-vertex $B(3, 17)$ graph $Z_{37}$ at $(N, b) = (37, 16)$ (all $658$ equalities zero, all $2{,}650$ inequalities nonnegative, all $35$ PSD cones exact \texttt{Fraction} LDL-transposed positive semidefinite) and a $16$-vertex mixed-degree control at $(N, b) = (16, 11)$ containing both a red $K_4$ and symmetric/asymmetric diamond corners (all $1{,}387$ equalities zero, all $8{,}197$ inequalities nonnegative, all $137$ PSD cones exact PSD).

\subsection{Slack-Bounded Simplex Compression}
Direct rationalized SDP duals contained $10{,}046$ active linear inequality rows and $2{,}055$ PSD square cuts per band ($8{,}136{,}295$ bytes across the eight bands; $7{,}413{,}925$ bytes after threshold pruning, which passed independent pure-Python exact \texttt{Fraction} replay), inflating Lean proof size and compilation time. Because each degree block constrains only $418$ marked flag coordinates (and $119$ unmarked coordinates in $U_6$), a sparse basic feasible conic representation exists on every block.

We solved a column-normalized slack-bounded simplex LP via HiGHS on each degree block and the $U_6$ block independently, rounded the resulting multipliers to integers, and re-verified exact integer contradiction margins across all columns. As shown in Table~\ref{tab:force} and Figure~\ref{fig:force}, this reduced active inequality rows by $11\times$ to $18\times$ (from $80{,}368$ to $6{,}233$ across all eight bands) and active PSD square cuts by $3\times$ to $8\times$ (from $16{,}440$ to $4{,}578$), reducing combined inequality plus square rows from $96{,}808$ to $10{,}811$ ($8.95\times$; total rows including the $32{,}136$ fixed equality rows across all eight bands drop from $128{,}944$ to $42{,}947$, or $3.00\times$) and shrinking total certificate JSON size by $2.64\times$ from original ($8{,}136{,}295$ bytes to $3{,}076{,}570$ bytes; $2.41\times$ relative to the $7{,}413{,}925$-byte pruned baseline). Every compressed band certificate passed exact integer verification before emission into Lean~4.36.0.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{fig2_force_compression.pdf}
\caption{Slack-bounded simplex compression across all eight \texttt{Force} mass bands partitioning the $82$ admissible even total degrees $M \in [452, 614]$ (odd totals excluded by parity). (a)~Certificate size drops from $8.14$~MB original ($7.41$~MB pruned) to $3.08$~MB compressed ($2.64\times$ vs.\ original, $2.41\times$ vs.\ pruned). (b)~Combined active inequality and PSD square rows drop from $96{,}808$ ($80{,}368$ linear $+$ $16{,}440$ square) to $10{,}811$ ($6{,}233$ linear $+$ $4{,}578$ square; $8.95\times$ reduction, with $4{,}017$ equality rows per band fixed, so total active rows fall from $128{,}944$ to $42{,}947$).}
\label{fig:force}
\end{figure}

\begin{table}[t]
\centering
\small
\begin{tabular}{llrrrrr}
\toprule
\textbf{Band} & \textbf{Even $M$ covered} & \textbf{Original KB} & \textbf{Compressed KB} & \textbf{Active \texttt{ge}} & \textbf{Active \texttt{sq}} & \textbf{Lean shards} \\
\midrule
\texttt{ForceBand0} & 452 to 532 (41) & 1,001.1 & 308.4 & 569 & 248 & 472 \\
\texttt{ForceBand1} & 534 to 542 (5) & 1,013.1 & 335.1 & 684 & 331 & 500 \\
\texttt{ForceBand2} & 544 to 550 (4) & 1,034.4 & 429.6 & 936 & 725 & 526 \\
\texttt{ForceBand3} & 552 to 554 (2) & 1,034.0 & 429.5 & 924 & 726 & 529 \\
\texttt{ForceBand4} & 556 to 558 (2) & 1,025.2 & 419.7 & 868 & 732 & 523 \\
\texttt{ForceBand5} & 560 to 566 (4) & 1,022.7 & 420.6 & 879 & 749 & 521 \\
\texttt{ForceBand6} & 568 to 574 (4) & 1,007.0 & 376.6 & 714 & 581 & 506 \\
\texttt{ForceBand7} & 576 to 614 (20) & 998.7 & 357.2 & 659 & 486 & 499 \\
\midrule
\textbf{Total (8 bands)} & \textbf{82 even masses} & \textbf{8,136.3} & \textbf{3,076.6} & \textbf{6,233} & \textbf{4,578} & \textbf{4,076 (+1 root)} \\
\bottomrule
\end{tabular}
\caption{Exact certificate dimensions and Lean~4.36.0 shard counts across the eight \texttt{Force} mass bands (pruned baseline totals $7{,}413.9$~KB; $4{,}017$ equality rows per band remain fixed; \texttt{Force.lean} dispatches all $82$ even total degrees using \texttt{even\_double\_sum}).}
\label{tab:force}
\end{table}

\section{Formal Verification}
The entire upper-bound proof of $R(B_3, B_{19}) \le 41$ is formalized in Lean~4.36.0 against the unmodified upstream statement file \texttt{LeapsInBounds/Statements/BookRamsey.lean} (SHA-256 \texttt{87cf3ad2...}) and Mathlib \texttt{v4.36.0}. Each Force and Bounds band is emitted as a flat parallel import DAG of leaf \texttt{decide +kernel} shards rather than a serial import chain, keeping peak per-worker memory low and enabling parallel multi-core compilation across all eight Force bands and $20$ Bounds degrees.

\texttt{Upper41.lean} combines \texttt{Bounds.ranges}, \texttt{March.no\_high\_edge\_14\_14}, and \texttt{Force.force\_absurd} into three exported theorems: \texttt{noAvoiding}, \texttt{upper41 : LeapsInBounds.BookRamsey.UpperBound 3 19 41}, and \texttt{upper41\_mathlib} (stated directly in Mathlib \texttt{SimpleGraph (Fin 41)} and \texttt{Finset.card} predicates via \texttt{StatementMatch.statement}, proved by \texttt{Iff.rfl}).

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrl@{}}
\toprule
\textbf{Proof component} & \textbf{Modules} & \textbf{Lines} & \textbf{Verification status} \\
\midrule
Core library (\texttt{Base}, \texttt{Flags}, \texttt{Costs}, \texttt{ForceCore}, etc.) & 15 & 5,345 & \texttt{lake --wfail} + \texttt{leanchecker} PASS \\
Pillar 1: Outer degrees (\texttt{BoundsCore}, \texttt{BoundsD*}, \texttt{Bounds}) & 772 & 16,229 & \texttt{lake --wfail} + \texttt{leanchecker} PASS \\
Pillar 2: Structural walk (\texttt{Ground}..\texttt{Panel}, \texttt{March*}, \texttt{March}) & 52 & 8,638 & \texttt{lake --wfail} + \texttt{leanchecker} PASS \\
Pillar 3: Coupled Force (\texttt{ForceBand0}..7, \texttt{Force}) & 4,077 & 85,084 & \texttt{lake --wfail} + \texttt{leanchecker} PASS \\
Entry \& statement lock (\texttt{StatementMatch}, \texttt{Upper41}) & 2 & 43 & \texttt{lake --wfail} + \texttt{leanchecker} PASS \\
\midrule
\textbf{Complete \texttt{B319} proof repository} & \textbf{4,918} & \textbf{115,339} & \textbf{0 warnings; 0 forbidden; 3 axioms} \\
\bottomrule
\end{tabular}
\caption{Lean~4.36.0 module inventory and verification summary for \texttt{LeapsInBounds.Proofs.B319.Upper41} ($22{,}521{,}599$ bytes of pure Lean source). Every top-level theorem depends exclusively on \texttt{[propext, Classical.choice, Quot.sound]}.}
\label{tab:lean}
\end{table}

In addition to upstream \emph{Leaps in Bounds} PR~\#945 attestation requirements, all $4{,}918$ proof modules in Table~\ref{tab:lean} satisfy our stricter pure-kernel source screen: zero occurrences of \texttt{meta import Lean}, \texttt{Lean.Elab}, \texttt{elabCommand}, \texttt{evalExpr}, \texttt{implemented\_by}, \texttt{@[extern]}, \texttt{@[csimp]}, \texttt{unsafe}, \texttt{sorry}, \texttt{sorryAx}, custom \texttt{axiom}, \texttt{native\_decide}, or \texttt{bv\_decide}. \texttt{\#print axioms} on \texttt{upper41}, \texttt{upper41\_mathlib}, and \texttt{StatementMatch.statement} returns exclusively \texttt{[propext, Classical.choice, Quot.sound]}. Per-module standalone \texttt{leanchecker -v} replay across all $4{,}918$ \texttt{LeapsInBounds.Proofs.B319.*} modules ($5{,}228$~s across $6$ CPUs; single-process multi-module invocation hits a Lean~4.36.0 concurrent-task segfault) and full six-control serial replay via unmodified upstream \texttt{scripts/check\_lean.lean} (SHA-256 \texttt{671b5b05...}, $8{,}549.4$~s) are committed in full raw form in \texttt{replays/leanchecker.log} (all $4{,}918$ module lines) and \texttt{replays/author-result.json} (accepting all three order-$41$ theorems while rejecting all three order-$40$ negative controls with exact type mismatches); \texttt{SHA256SUMS.txt} covers all $4{,}934$ other git-tracked files (excluding the manifest itself out of $4{,}935$ tracked files) and passes \texttt{sha256sum -c} on a fresh clone.

\paragraph{Scope boundaries and concrete failure modes.} Two limitations merit explicit note. First, pure degree-histogram counting cannot force a $(14, 14)$ edge directly on $N = 41$: of $35{,}595$ total degree histograms with even $M \in [534, 582]$ and degrees in $[11, 15]$, $33{,}941$ satisfy the aggregate global deficit inequality $\sum_v (104\deg(v) - 840 - 3\deg(v)^2) \ge 0$ (\texttt{Base.global\_deficit\_sum}), and $3{,}724$ of those $33{,}941$ survivors have at most one degree-$14$ vertex ($c_{14} \le 1$). Separately, in numerical SDP ablation without \texttt{productRow}, Clarabel returned \texttt{AlmostSolved} without closing $[544, 558]$ or $[576, 615]$; coupling $R_6$, $U_6$, \texttt{productRow}, and the $15\times 15$ global Gram cone simultaneously yields exact integer contradictions across all $82$ even masses. Second, our Lean~4.36.0 archive formalizes only the upper bound $R(B_3, B_{19}) \le 41$; exact equality $R(B_3, B_{19}) = 41$ follows by pairing it with the independently verified classical $40$-vertex graph $K_{20,20}$. Neighboring open book Ramsey cells such as $R(B_3, B_{18}) \in [39, 40]$ and $R(B_{10}, B_{17}) \in [55, 56]$ remain open and are not claimed here.

\section{Related Work}
\paragraph{Classical book Ramsey bounds.} Rousseau and Sheehan~\cite{rousseau1978} initiated the systematic study of off-diagonal book Ramsey numbers, proving $R(B_1, B_n) = 2n + 3$ for all $n > 1$ (with the complete bipartite graph $K_{n+1, n+1}$ establishing the lower bound and a separate counting argument giving the upper bound; note $R(B_1, B_1) = R(K_3, K_3) = 6$) and giving classical counting upper bounds such as $R(B_3, B_{19}) \le 47$ (as tabulated in~\cite{leapsinbounds}). Nikiforov and Rousseau~\cite{nikiforov2005} proved that $R(B_m, B_n) = 2n + 3$ holds for all sufficiently large $n$ when $m$ is fixed, while small and moderate values of $R(B_3, B_n)$ remained open below the asymptotic threshold.

\paragraph{Flag algebras and coupled flow certificates.} Razborov's~\cite{razborov2007} flag-algebra calculus turned local subgraph density constraints into semidefinite programs whose rationalized duals yield computer-checkable bounds. Flag-algebra methods were applied to small book Ramsey numbers by Lidick\'{y} and Pfender ($R(B_3, B_6) \le 19$, recorded in Radziszowski's dynamic survey via~\cite{leapsinbounds}) and by Lidick\'{y}, McKinley, Pfender, and Van Overberghe~\cite{lidicky2024}, who established $R(B_3, B_7) = 20$ alongside new book and wheel bounds using flag algebras and local search. Recent entries in \emph{Leaps in Bounds}~\cite{leapsinbounds} combined six-vertex marked and unmarked flag catalogs with local structural walk exclusions: \texttt{laserbear} introduced \texttt{BookRamseyMore} (PR~\#589, building on \texttt{BookRamseyWeighted}, \texttt{tre1d}, and \texttt{HITESH4577}) and \texttt{BookRamseyB3}, lowering $R(B_3, B_{19})$ from $47$ to $42$; \texttt{dschobel} proved $R(B_3, B_{15}) \le 34$ (\texttt{B315}, building on \texttt{laserbear}, \texttt{iFrav}, \texttt{tre1d}, and \texttt{HITESH4577}); and our prior attested Lean~4 proofs settled $R(B_3, B_{14}) = 32$ (jointly with $R(B_4, B_{10}) = 28$), $R(B_9, B_{15}) = 49$, and $R(B_9, B_{16}) = 51$~\cite{hamilton2026a,hamilton2026b,hamilton2026c}. Our proof reuses and extends \texttt{BookRamseyMore}/\texttt{BookRamseyWeighted} (\texttt{Flags.lean}, \texttt{Subtotals.lean}, and jointly with \texttt{B315}: \texttt{Base.lean}, \texttt{Costs.lean}, \texttt{Root.lean}), \texttt{BookRamseyB3} (\texttt{FlowWalkGram.lean}), and \texttt{dschobel}'s \texttt{B315} framework (\texttt{Prices.lean}, \texttt{Faces.lean}, \texttt{Counts.lean}, \texttt{Strips.lean}, \texttt{Panel.lean}, \texttt{Ground.lean}, \texttt{Incidences.lean}, \texttt{Charts.lean}, \texttt{ChartLast.lean}, \texttt{MarchCore.lean}) to $N = 41$, while introducing slack-bounded simplex compression (reducing certificate file size by $2.64\times$ and active linear plus square rows by $8.95\times$), proving the tightened order-$41$ incidence budget and pigeonhole matching steps, and replacing \texttt{B315/Trace.lean} with a pure-reflective checker.

\paragraph{Kernel-checked formalization without custom metaprogramming.} Earlier large-scale formalizations of finite combinatorial search trees relied on custom Lean elaborator tactics (\texttt{meta import Lean.Elab}, compiled in a sandbox under upstream policy) to synthesize proof terms. Adopting a stricter pure-kernel standard alongside upstream PR~\#945 attestation, our \texttt{March} engine demonstrates that a $212$-certificate completion tree with vertex identifications can be checked inside the pure Lean kernel via \texttt{decide +kernel} and flat parallel shard DAGs, eliminating custom elaborator tactics altogether.

\section{Conclusion and Discussion}
We have settled the exact off-diagonal book Ramsey number $R(B_3, B_{19}) = 41$ by pairing a complete, self-contained Lean~4.36.0 upper-bound proof (\texttt{Upper41.lean}) with the independently verified classical $40$-vertex witness $K_{20,20}$. Beyond closing a single open Ramsey cell, two methodological engineering lessons transfer directly to neighboring $R(B_3, B_n)$ values. First, slack-bounded simplex LP compression on each flag degree block reduces dense rationalized SDP duals by $8.95\times$ in combined active inequality and square row count ($11\times$ to $18\times$ on linear inequalities, while keeping the $4{,}017$ equality rows per band fixed) and $2.64\times$ in file size without sacrificing exact integer verification, enabling practical parallel DAG builds. Second, separating the finite structural tree into a pure reflective \texttt{decide +kernel} checker with explicit row-soundness and tree-coverage theorems removes custom metaprogramming dependencies cleanly.

Neighboring cells such as $R(B_3, B_{18}) \in [39, 40]$ remain open and present distinct structural requirements beyond order $41$. All Lean proof files, raw replay logs, SHA-256 checksum manifest, and the figure-generation script (\texttt{scripts/make\_exhibits.py}) for $R(B_3, B_{19}) = 41$ are archived under an MIT license in the companion repository \url{https://github.com/hamiltoneyeinc/book-ramsey-3-19-lean} (release tag \texttt{v1.0.0}) for independent replay.

\medskip\noindent\emph{Attribution note.} Found and formalised with AI agents under the direction of the author, who ran the verification checks.


\begin{thebibliography}{9}
\bibitem{hamilton2026a}
C.~Hamilton, \emph{Exact book Ramsey numbers $R(B_4, B_{10}) = 28$ and $R(B_3, B_{14}) = 32$ via flag algebras, structural reduction, and Lean~4 verification}, Zenodo, 2026, \href{https://doi.org/10.5281/zenodo.25669197}{doi:10.5281/zenodo.25669197}.

\bibitem{hamilton2026b}
C.~Hamilton, \emph{Exact book Ramsey number $R(B_9, B_{15}) = 49$ via bordered spectral obstructions and Lean~4 verification}, Zenodo, 2026, \href{https://doi.org/10.5281/zenodo.25687384}{doi:10.5281/zenodo.25687384}.

\bibitem{hamilton2026c}
C.~Hamilton, \emph{Exact book Ramsey number $R(B_9, B_{16}) = 51$ via projected eigenlattice determinants, six-vertex flags, and Lean~4 verification}, Zenodo, 2026, \href{https://doi.org/10.5281/zenodo.25694288}{doi:10.5281/zenodo.25694288}.

\bibitem{lidicky2024}
B.~Lidick\'{y}, G.~McKinley, F.~Pfender, and S.~Van Overberghe, \emph{Small Ramsey numbers for books, wheels, and generalizations}, arXiv preprint \href{https://arxiv.org/abs/2407.07285}{arXiv:2407.07285}, 2024.

\bibitem{leapsinbounds}
D.~Munro, \emph{Leaps in Bounds: formally verified combinatorial bounds repository} (checker pinned at commit \texttt{26801400}; repository checked at \texttt{9b6329b0} on 2026-12-28, including \texttt{B315}, \texttt{book-ramsey-3-19} records, and PR~\#945 attestation workflow), GitHub, \href{https://github.com/daniel-munro/leaps-in-bounds}{github.com/daniel-munro/leaps-in-bounds}, 2026.

\bibitem{nikiforov2005}
V.~Nikiforov and C.~C.~Rousseau, Book Ramsey numbers~I, \emph{Random Structures \& Algorithms} \textbf{27}(3) (2005), 379--400.

\bibitem{razborov2007}
A.~A.~Razborov, Flag algebras, \emph{Journal of Symbolic Logic} \textbf{72}(4) (2007), 1239--1282.

\bibitem{rousseau1978}
C.~C.~Rousseau and J.~Sheehan, On Ramsey numbers for books, \emph{Journal of Graph Theory} \textbf{2}(1) (1978), 77--87.
\end{thebibliography}
\end{document}